\documentclass[10pt,letterpaper,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage{amssymb}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{BronteRed}{HTML}{A43C3C}
\definecolor{KleinBlue}{HTML}{002FA7}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=BronteRed,
  citecolor=KleinBlue,
  urlcolor=black,
  pdfauthor={Yunkai Ji},
  pdftitle={Manin components on weak Fano varieties},
  pdfkeywords={Geometric Manin's conjecture, weak Fano varieties, rational curves}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\PP}{\mathbb P}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cO}{\mathcal O}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Mor}{Mor}
\DeclareMathOperator{\Eff}{Eff}
\DeclareMathOperator{\Int}{Int}
\DeclareMathOperator{\Nef}{Nef}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\Supp}{Supp}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\A}{\mathbb A}
\newcommand{\cE}{\mathcal E}
\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\Spec}{Spec}
\newcommand{\et}{\text{\'et}}
\newcommand{\tors}{\mathrm{tors}}

\title{Manin components on weak Fano varieties}
\author{Yunkai Ji}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{\href{mailto:blsm96197@gmail.com}{blsm96197@gmail.com}}
\urladdr{\href{https://friedrichsan.github.io/}{https://friedrichsan.github.io/}}

\begin{document}

\begin{abstract}
Let $X$ be a smooth weak Fano variety of positive dimension over
$\C$. We prove that on a translate of the nef cone of curves every
class of $1$-cycles modulo algebraic equivalence is represented by
a Manin component whose general member is very free and whose
evaluation morphism has geometrically integral general fibre.
In particular, for each integral numerical class on the translate
there are at least $|\Br(X)|$ such components.

We give a counterexample to the uniqueness part of Tanimoto's
Conjecture~7.4.10. We construct a smooth weak Fano $6$-fold $X$
with $\rho(X)=2$ and $\Br(X)=0$ and a class $\beta$ of $1$-cycles
modulo algebraic equivalence whose numerical class is in the interior
of the nef cone of curves. For any integer $m\ge2$ there are two
distinct Manin components $M_m$ and $M'_m$ of class $m\beta$.
The geometric generic fibre of evaluation has three irreducible
components for $M_m$ and is integral for $M'_m$.
\end{abstract}

\maketitle

\section{Introduction}

We work over an algebraically closed field of characteristic $0$,
and by the Lefschetz principle we may deal with complex varieties.
Let $X$ be a smooth projective variety of positive dimension.
We say that $X$ is \emph{weak Fano} if $-K_X$ is nef and big.
Denote by $B_1(X)$ (resp.\ $N_1(X)_{\Z}$) the group of $1$-cycles
with integral coefficients modulo algebraic (resp.\ numerical)
equivalence. Write
\[
  q\colon B_1(X)\longrightarrow N_1(X)_{\Z}
\]
for the natural surjection. Put
$\Nef_1(X)=\overline{\Eff}^{\,1}(X)^\vee\subseteq N_1(X)_{\R}$,
where $\overline{\Eff}^{\,1}(X)$ is the pseudo-effective cone of
divisors. Denote by $\Br(X)$ the cohomological Brauer group of $X$.

Let $M$ be an irreducible component of $\Mor(\PP^1,X)$ with its
reduced structure. For $f\in M$ put $[f]=[f_*[\PP^1]]\in B_1(X)$.
Since the graphs of the morphisms in $M$ form a flat family over
$M$, $[f]$ is independent of the choice of $f\in M$. Put $[M]=[f]$.
We say that $M$ is \emph{dominant} if the evaluation morphism
\[
  \ev_M\colon\PP^1\times M\longrightarrow X,\qquad (t,f)\longmapsto f(t)
\]
is dominant.

Suppose that $X$ is weak Fano. In \cite[Conjecture~7.4.10]{Tan26},
Tanimoto conjectured that there exists an integral nef class $\tau$
such that every algebraic equivalence class of rational curves with
numerical class in $\tau+\Nef_1(X)$ is represented by a unique
Manin component. We use \cite[Definitions~7.4.8 and~7.4.9]{Tan26}
throughout. We recall the definitions for dominant components in
Section~\ref{sec:free}.

\begin{theorem}\label{main}
Let $X$ be a smooth weak Fano variety of positive dimension over $\C$.
There exists $\tau\in\Int\Nef_1(X)\cap N_1(X)_{\Z}$ such that for
any $\beta\in B_1(X)$ with $q(\beta)\in\tau+\Nef_1(X)$, there is a
Manin component $M\subseteq\Mor(\PP^1,X)$ with $[M]=\beta$ satisfying
the following.
\begin{enumerate}
\item[{\rm (1)}] A general member of $M$ is very free.
\item[{\rm (2)}] The general fibre of $\ev_M$ is geometrically integral.
\item[{\rm (3)}] Let $g\colon Y\to X$ be a dominant generically finite
morphism of degree $>1$ from a projective variety. There is a nonempty
open subset $M_g\subseteq M$ such that no $f\in M_g$ lifts to $Y$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{count}
With notation as in Theorem~\ref{main}, for any
$\alpha\in(\tau+\Nef_1(X))\cap N_1(X)_{\Z}$ there are at least
$|\Br(X)|$ Manin components of numerical class $\alpha$ satisfying
{\rm (1)--(3)} of Theorem~\ref{main}.
\end{corollary}

\begin{proof}
By Lemma~\ref{cycles}, $\#q^{-1}(\alpha)=|\ker q|=|\Br(X)|$.
Apply Theorem~\ref{main} to each $\beta\in q^{-1}(\alpha)$.
\end{proof}

Even if $\Br(X)=0$, the Manin component need not be unique.

\begin{theorem}\label{six}
There exist a smooth weak Fano $6$-fold $X$ over $\C$ and a class
$\beta\in B_1(X)$ with
\[
  \rho(X)=2,\qquad \Br(X)=0,\qquad q(\beta)\in\Int\Nef_1(X)
\]
such that for any integer $m\ge2$ there are two distinct Manin
components $M_m,M'_m\subseteq\Mor(\PP^1,X)$ with
\[
  [M_m]=[M'_m]=m\beta.
\]
A general member of each of $M_m$ and $M'_m$ is a very free embedding.
The geometric generic fibre of $\ev_{M_m}$ has three irreducible
components and that of $\ev_{M'_m}$ is integral.
\end{theorem}

For any $\tau\in N_1(X)_{\R}$, as $q(\beta)\in\Int\Nef_1(X)$,
\[
  q(\beta)-\frac1m\tau\in\Nef_1(X),\qquad
  q(m\beta)\in\tau+\Nef_1(X)\qquad(m\gg0).
\]
Thus Theorem~\ref{six} gives a counterexample to
\cite[Conjecture~7.4.10]{Tan26}.

For a free morphism $f\colon\PP^1\to X$ we have
\[
  \dim_f\Mor(\PP^1,X)=h^0(\PP^1,f^*T_X)=\dim X-K_X\cdot q([f]).
\]
Thus the components containing free curves of a given numerical
class have the same dimension. In Batyrev's heuristic one counts
rational points over a function field by counting rational curves
on $X$ meeting a fixed nonempty open subset of $X$ (see
\cite[\S7.3]{Tan26}). For any dominant component $M$, a general
member of $M$ meets any given nonempty open subset of $X$.

In \cite[Definition~6.2 and Conjecture~6.5]{LT}, Lehmann and Tanimoto
considered rational factorizations of $\ev_M$ and conjectured
uniqueness for a fixed numerical class in the relative interior of
the face $F(X,L)$. For $L=-K_X$ we have $F(X,L)=\Nef_1(X)$.
In \cite{Err}, Lehmann proposed to replace numerical equivalence
by algebraic equivalence. In \cite[Definition~7.1]{BLRT} the authors
considered dominant maps $N\to M$ induced by generically finite
morphisms $W\to X$, where $N$ is a component of $\Mor(\PP^1,W)$.
By Remark~\ref{versions}, $M_m$ and $M'_m$ in Theorem~\ref{six}
are also Manin components in the sense of \cite[Definition~6.2]{LT}.

For $X$ smooth and projective over $\C$,
$\Br_{\rm nr}(\C(X)/\C)\cong\Br(X)$. In \cite[Conjecture~2.10]{Oka},
Okamura conjectured that the number of Manin components of each
integral numerical class on a translate of $\Nef_1(X)$ is
$|\Br_{\rm nr}(\C(X)/\C)|$. Corollary~\ref{count} gives the lower
bound for smooth weak Fano varieties. In Theorem~\ref{six} we have
$|\Br(X)|=1$ and at least two Manin components of numerical class
$mq(\beta)$ for every $m\ge2$ (see Remark~\ref{versions}).
In \cite[Conjecture~4.5]{Tan21} the number is only conjectured
to be constant on a translate.

For a smooth Fano $3$-fold, by \cite[Corollary~3.25]{BJ} each integral
class on a translate of $\Nef_1(X)$ is represented by a very free
rational curve. The component containing the curve is Manin by the
proof of \cite[Proposition~3.26]{BJ}. See also
\cite[Lemma~7.5 and Remark~7.6]{BLRT} for $-K_X$ very ample.
For a smooth Fano variety of arbitrary dimension, by
\cite[Theorem~1.5]{JLR} each rational ray in $\Int\Nef_1(X)$ contains
the class of a very free rational curve. For the product
$X\times\PP^1\to\PP^1$, \cite[Corollary~2.10]{Gon} gives a Manin
component on each such ray and, if $\rho(X)=1$, in every sufficiently
large degree. If moreover $\ker q$ is finite, the assertion holds
for each algebraic equivalence class of sufficiently large degree.

In the proof of Theorem~\ref{main} we take free morphisms
$f_i\colon\PP^1\to X$, $1\le i\le r$, such that
\[
  B_1(X)=\sum_i\Z[f_i],\qquad
  \Nef_1(X)=\sum_i\R_{\ge0}q([f_i]).
\]
By Lemma~\ref{semigroup} there exists $\delta\in B_1(X)$ such that
\[
  \delta+q^{-1}(\Nef_1(X))\subseteq\sum_i\Z_{\ge0}[f_i].
\]
A very free curve need not belong to a Manin component
\cite[Remark~3.27]{BJ}. By \cite[Theorem~3 and Corollary~5]{Kol03}
we take a component $M_0$ satisfying Theorem~\ref{main}(1) and~(3).
For $\beta\in[M_0]+\delta+q^{-1}(\Nef_1(X))$, write
\[
  \beta=[M_0]+\sum_i m_i[f_i],\qquad m_i\in\Z_{\ge0}.
\]
Take a general member $f$ of $M_0$. For each $i$ attach $m_i$
deformations of $f_i$ to $f$ and smooth the comb. If a general
smoothing lifts to a fixed finite cover of $X$, then so does $f$
by Lemma~\ref{closed}.

Let $S=\PP^1\times\PP^1$. In \cite[Example~7.4.7]{Tan26} the
morphism $\operatorname{Bl}_{\Delta}(S\times S)\to\Hilb^2(S)$ is
of degree $2$ and ramifies along the exceptional divisor of the
blow-up of the diagonal $\Delta$. Denote by $E$ the divisor of
nonreduced subschemes of $\Hilb^2(S)$ and by $R$ the ramification
divisor. For the double cover $g$ we have
\[
  g^*E=2R,\qquad E\cdot g_*\lambda=0\quad\text{if }R\cdot\lambda=0.
\]
In fact, by Proposition~\ref{strength}, if $q([M])\in\Int\Nef_1(X)$
and a general member of a dominant component $M$ lifts to a fixed
normal finite cover of degree $>1$, then the cover is non-Galois.

In Sections~\ref{sec:geometry} and~\ref{sec:cubic} we consider the map
\[
  ([p_1]+[p_2],p_3)\longmapsto [p_1]+[p_2]+[p_3]
\]
for three points in a fibre of a plane bundle over $\PP^6$. Over
$2[p]+[q]$ with $p\ne q$, the choice $p_3=q$ gives an unramified
point of the cover of degree $3$. On the resolutions $Y$ and $X$
we obtain an \'etale morphism $\varphi|_U\colon U\to X$, where
$\codim_Y(Y\setminus U)\ge2$. Let $Z$ be the normalization of $X$
in $\C(Y)$. By Lemma~\ref{open}, $U\subseteq Z$. Take $u_0,u_1$
in the family $N$ of Lemma~\ref{good} such that each
$\varphi\circ u_i$ lifts uniquely to $Z$ (Lemma~\ref{fields}).
Suppose that $\varphi(u_0(t))=\varphi(u_1(0))$. If $u_0(t)=u_1(0)$,
we can glue $u_0$ and $u_1$ on $Y$. If $u_0(t)\ne u_1(0)$, the map
obtained by gluing $\varphi\circ u_0$ and $\varphi\circ u_1$ on $X$
does not lift to $Z$ since the two lifts disagree at the node.
Smoothing the two curves on $X$ gives $M_2$ and $M'_2$. The proof
of Theorem~\ref{six} does not use Lemma~\ref{cycles}.

For Fano fibrations, in \cite[Remark~4.8 and Definitions~4.10
and~4.11]{LRT} the authors also exclude geometrically non-Galois
adjoint rigid $a$-covers. Imposing the same condition on covers of
$X$ excludes $M_m$ but not $M'_m$ (Remark~\ref{cubicremark}).
In view of Theorem~\ref{main} and Proposition~\ref{strength} we ask
the following question.

\medskip
\noindent\textbf{Question.}
Let $X$ be a smooth weak Fano variety of positive dimension over $\C$.
Does there exist an integral nef class $\tau$ such that for every
$\beta\in B_1(X)$ with $q(\beta)\in\tau+\Nef_1(X)$ there is at most
one dominant component $M\subseteq\Mor(\PP^1,X)$ with $[M]=\beta$
such that the general fibre of $\ev_M$ is geometrically integral?

\medskip
\noindent\textbf{Methodology.}
ChatGPT (OpenAI) assisted in developing and checking the proofs of
Theorems~\ref{main} and~\ref{six} and in preparing the manuscript.

\section{Generically finite maps and free curves}\label{sec:free}

Let $X$ be a smooth weak Fano variety and put $L=-K_X$. Let
$g\colon W\to X$ be a dominant generically finite morphism from
a smooth projective variety. Denote by $R_g$ the ramification
divisor of $g$. Write
\[
  K_W=g^*K_X+R_g,\qquad
  a(W,g^*L)=\inf\{t\in\R\mid K_W+tg^*L\text{ is pseudo-effective}\}.
\]
We say that $g$ is an \emph{$a$-cover} if $a(W,g^*L)=a(X,L)=1$.
In this case put
\[
  F(W,g^*L)=\{\lambda\in\Nef_1(W)\mid R_g\cdot\lambda=0\}.
\]
We say that $g$ is \emph{adjoint rigid} if $\kappa(R_g)=0$, and
\emph{face-contracting} if $g_*$ is not injective on $F(W,g^*L)$.

By \cite[Definition~7.4.8]{Tan26}, $g$ is \emph{exceptional} if one
of the following holds.
\begin{enumerate}
\item[{\rm (1)}] $a(W,g^*L)>1$.
\item[{\rm (2)}] $g$ is an $a$-cover and $\kappa(R_g)>0$.
\item[{\rm (3)}] $g$ is a face-contracting $a$-cover and $\kappa(R_g)=0$.
\end{enumerate}
Let $M\subseteq\Mor(\PP^1,X)$ be a dominant component. Suppose
that $g$ induces a dominant morphism
\[
  g_*\colon N\longrightarrow M,\qquad u\longmapsto g\circ u
\]
from a dominant component $N\subseteq\Mor(\PP^1,W)$. We have
$\ev_M\circ(1_{\PP^1}\times g_*)=g\circ\ev_N$. Thus the dominance
of $g$ follows from that of $g_*$ and $\ev_M$. By
\cite[Definition~7.4.9]{Tan26}, $M$ is a \emph{Manin component} if
no exceptional $g$ induces such a morphism.

\begin{lemma}\label{criterion}
Let $X$ and $P$ be smooth weak Fano varieties and let $g\colon W\to X$
be a dominant generically finite morphism from a smooth projective
variety. Put $L=-K_X$. Assume that there are birational morphisms
$p\colon S\to P$ and $r\colon S\to W$ from a smooth projective variety.
Put $b=g\circ r$ and denote by $A_i$ all the $p$-exceptional prime
divisors. Assume that
\[
 b^*K_X\sim_{\Q} p^*K_P,\qquad
 N^1(S)_{\R}=b^*N^1(X)_{\R}+\sum_i\R[A_i].
\]
Then $a(W,g^*L)=1$, $\kappa(R_g)=0$ and $g_*$ is injective on
$F(W,g^*L)$. In particular $g$ is not exceptional.
\end{lemma}

\begin{proof}
Since $P$ is smooth,
\[
  R_b\sim_{\Q}K_S-p^*K_P=\sum_i a_iA_i,\qquad a_i>0.
\]
For any sufficiently divisible positive integer $m$ we have
\[
  p_*\cO_S(mR_b)\cong p_*\cO_S\Bigl(m\sum_i a_iA_i\Bigr)=\cO_P
\]
as each $A_i$ is $p$-exceptional and $P$ is normal. Thus
$\kappa(R_b)=0$. For $t<1$,
\[
  p_*(K_S+t b^*L)\equiv(1-t)K_P
\]
is not pseudo-effective since $-K_P$ is big. Hence $a(S,b^*L)=1$.

Let $\lambda\in F(S,b^*L)$. Since $\lambda$ is nef,
\[
  0=R_b\cdot\lambda=\sum_i a_i(A_i\cdot\lambda),\qquad
  A_i\cdot\lambda\ge0
\]
gives $A_i\cdot\lambda=0$ for all $i$. For any divisor $D$ on $X$,
$b^*D\cdot\lambda=D\cdot b_*\lambda$. As
$N^1(S)_{\R}=b^*N^1(X)_{\R}+\sum_i\R[A_i]$, $b_*$ is injective
on $F(S,b^*L)$.

Write $K_S=r^*K_W+R_r$. Since $R_r\ge0$ is $r$-exceptional,
\begin{align*}
  K_S+t b^*L&=r^*(K_W+t g^*L)+R_r,\\
  r_*(K_S+t b^*L)&=K_W+t g^*L,\\
  r_*\cO_S(mR_b)&\cong\cO_W(mR_g)\otimes r_*\cO_S(mR_r)
                 \cong\cO_W(mR_g)\qquad(m\ge0).
\end{align*}
Thus $a(W,g^*L)=a(S,b^*L)=1$ and $\kappa(R_g)=\kappa(R_b)=0$.
For $\mu\in F(W,g^*L)$ let $\widetilde\mu\in N_1(S)_{\R}$ be
defined by $D\cdot\widetilde\mu=r_*D\cdot\mu$ for any divisor $D$
on $S$. If $D\ge0$, then $r_*D\ge0$. Hence $\widetilde\mu$ is nef and
\[
  R_b\cdot\widetilde\mu=R_g\cdot\mu=0,\qquad
  r_*\widetilde\mu=\mu,\qquad b_*\widetilde\mu=g_*\mu.
\]
The injectivity of $b_*$ on $F(S,b^*L)$ gives the injectivity of
$g_*$ on $F(W,g^*L)$.
\end{proof}

In particular, if $g$ is birational, take $P=X$, $S=W$, $p=g$ and
$r=1_W$ in Lemma~\ref{criterion}. Then $g$ is not exceptional.

Let $X$ be a smooth projective variety of positive dimension. For
$t\in\PP^1$ write $\ev_t\colon\Mor(\PP^1,X)\to X$ for evaluation
at $t$. A nonconstant morphism
$f\colon\PP^1\to X$ is \emph{free} (resp.\ \emph{very free}) if $f^*T_X$
is globally generated (resp.\ ample). Equivalently,
$H^1(\PP^1,f^*T_X(-1))=0$ (resp.\ $H^1(\PP^1,f^*T_X(-2))=0$).
In particular, $\Mor(\PP^1,X)$ is smooth at any free morphism and
evaluation at any fixed point of $\PP^1$ is smooth there.

\begin{lemma}\label{closed}
Let $h\colon Z\to X$ be a finite morphism of projective varieties.
Fix an ample Cartier divisor $H$ on $X$. In the space of $n$-pointed
stable maps of genus $0$ and $H$-degree $d$ to $X$, the locus of maps
which lift to $Z$ is closed.
\end{lemma}

\begin{proof}
Choose $m>0$ such that $mH$ and $mh^*H$ are very ample. Denote by
$\overline M_{0,n}(Z,h^*H,d)$ the coarse moduli space of $n$-pointed
stable maps to $Z$ of genus $0$ and $h^*H$-degree $d$. By
\cite[Theorem~1 and \S5.1]{FP} this space is projective, as one
can use the embedding defined by $|mh^*H|$ and fix the degree $md$.
For a morphism $u\colon D\to Z$ and an irreducible component $D_i$
of $D$,
\[
  \dim u(D_i)=0\quad\Longleftrightarrow\quad
  \dim (h\circ u)(D_i)=0
\]
since $h$ is finite. Thus the image of the proper morphism
\[
  h_*\colon\overline M_{0,n}(Z,h^*H,d)\longrightarrow
  \overline M_{0,n}(X,H,d),\qquad [u]\longmapsto[h\circ u]
\]
is precisely the locus of stable maps which lift to $Z$.
\end{proof}

We identify $\Mor(\PP^1,X)$ with the open subspace of
$\overline M_{0,3}(X)$ parametrizing maps from smooth curves by
putting the three marked points at $0,1,\infty$. In particular,
Lemma~\ref{closed} applies to parametrized maps.

\begin{lemma}\label{handle}
Let $X$ be rationally connected. There exists a component
$M_0\subseteq\Mor(\PP^1,X)$ satisfying {\rm (1)} and {\rm (3)}
of Theorem~\ref{main}.
\end{lemma}

\begin{proof}
Let $k$ be an algebraic closure of $\C(X)$ and let
$x\in X_k(k)$ be the geometric generic point of $X$.
By \cite[Theorem~3]{Kol03} there is an irreducible family of very
free morphisms $f\colon\PP^1_k\to X_k$ with $f(0)=x$ as in
\cite[Corollary~5]{Kol03}. Since $\Mor(\PP^1_k,X_k)$ is smooth at
each $f$, the family is contained in $(M_0)_k$ for a unique
component $M_0$ of $\Mor(\PP^1,X)$.

Fix $g\colon Y\to X$ as in Theorem~\ref{main}(3). Let
$Y\to Z\xrightarrow{h}X$ be the Stein factorization of $g$.
Take a nonempty open subset $U\subseteq X$ such that
$h^{-1}(U)\to U$ is finite \'etale. Then $x\in U_k$. Denote by
$G$ the image of $\pi_1^{\et}(U_k,x)$ in the permutation group of
$h_k^{-1}(x)$. Since $h^{-1}(U)_k$ is integral, $G$ acts transitively
on $h_k^{-1}(x)$. By \cite[Corollary~5]{Kol03}, for general $f$
the composition
\[
  \pi_1^{\et}(f^{-1}(U_k),0)\longrightarrow
  \pi_1^{\et}(U_k,x)\longrightarrow G
\]
is surjective. Thus the finite \'etale cover
\[
  f^{-1}(U_k)\times_{U_k}h_k^{-1}(U_k)\longrightarrow f^{-1}(U_k)
\]
is connected of degree $\deg g>1$. A section would give a nonempty
proper open and closed subset of the source, a contradiction.
Hence $f$ does not lift to $Z_k$. By Lemma~\ref{closed} the
morphisms in $M_0$ lifting to $Z$ form a proper closed subset of
$M_0$. No member of the complement lifts to $Y$.
\end{proof}

\begin{lemma}\label{comb}
Let $u\colon D=D_0\cup\cdots\cup D_s\to X$ be a comb of rational
curves with handle $D_0$ and teeth $D_1,\ldots,D_s$. Mark three
distinct smooth points on $D_0$. Assume that $f=u|_{D_0}$ is very
free and $u_i=u|_{D_i}$ is free for each $i\ge1$. Then $[u]$ lies
on a unique irreducible component of $\overline M_{0,3}(X)$ and
a general member of this component is a very free morphism from
$\PP^1$ of class $[f]+\sum_i[u_i]$ in $B_1(X)$.
\end{lemma}

\begin{proof}
Let $p,q$ be the first two marked points and let $t_i$ be the node
$D_0\cap D_i$, $1\le i\le s$. Tensoring the normalization sequence
of $D$ with $u^*T_X(-p-q)$ gives
\[
  0\to u^*T_X(-p-q)\to f^*T_X(-p-q)\oplus
  \bigoplus_{i=1}^s u_i^*T_X\to\bigoplus_{i=1}^s T_{X,f(t_i)}\to0,
\]
where we regard the sheaves on $D_i$ and $t_i$ as sheaves on $D$.
Since each $u_i$ is free,
$H^0(D_i,u_i^*T_X)\to T_{X,f(t_i)}$ is surjective. Thus
\[
  H^1(D,u^*T_X(-p-q))\cong H^1(D_0,f^*T_X(-p-q))\oplus
    \bigoplus_{i=1}^s H^1(D_i,u_i^*T_X)=0
\]
as $f$ is very free. In particular $H^1(D,u^*T_X)=0$. Hence the
stack of stable maps is smooth over the stack of prestable curves
at $[u]$ and we can smooth all the nodes of $D$. The completed
local ring of the coarse moduli space at $[u]$ is the invariant
ring of a power series ring under the finite stabilizer of $[u]$.
Thus $[u]$ belongs to a unique component.

By semicontinuity a general smoothing $u_t$ is very free. Pushing
forward the cycles of the fibres of a smoothing over a smooth
pointed curve to $X$ gives
\[
  [u_t]=[u_*[D]]=[f]+\sum_{i=1}^s[u_i]\quad\text{in }B_1(X).
  \qedhere
\]
\end{proof}

\begin{lemma}\label{eval}
Let $M\subseteq\Mor(\PP^1,X)$ be a dominant component. Assume
that for each normal finite cover $Z\to X$ of degree $>1$ a
general member of $M$ does not lift to $Z$. Then $\C(X)$ is
algebraically closed in $\C(\PP^1\times M)$ and the general fibre
of $\ev_M$ is geometrically integral.
\end{lemma}

\begin{proof}
Let $V$ be the smooth locus of $M$ and $K$ the relative algebraic
closure of $\C(X)$ in $\C(\PP^1\times V)$. This is a finite
extension of $\C(X)$. Let $Z$ be the normalization of $X$ in $K$.
Since $\PP^1\times V$ is normal, the inclusion
$K\subseteq\C(\PP^1\times V)$ induces a factorization
\[
  \ev_M|_{\PP^1\times V}\colon
  \PP^1\times V\xrightarrow{\widetilde{\ev}} Z\longrightarrow X.
\]
For each $f\in V$ the restriction of $\widetilde{\ev}$ to
$\PP^1\times\{f\}$ lifts $f$ to $Z$. Thus $[K:\C(X)]=1$ by
assumption. In characteristic $0$ this means that the generic
fibre of $\ev_M$ is geometrically integral. Hence the general
fibre of $\ev_M$ is geometrically integral.
\end{proof}

For $X\times\PP^1\to\PP^1$ with $X$ smooth Fano, see
\cite[Lemma~2.2, Proposition~2.3 and Theorem~2.4]{Gon}.
We give the argument for covers of a smooth weak Fano variety
$X$. See also \cite[Proposition~5.15]{LT}.

\begin{proposition}\label{strength}
Let $X$ be a smooth weak Fano variety, $L=-K_X$ and
$M\subseteq\Mor(\PP^1,X)$ a dominant component with
$q([M])\in\Int\Nef_1(X)$. Then the following are equivalent.
\begin{enumerate}
\item[{\rm (1)}] The general fibre of $\ev_M$ is geometrically integral.
\item[{\rm (2)}] For each finite cover $h\colon Z\to X$ of degree
$>1$ with $Z$ normal, a general member of $M$ does not lift to $Z$.
\item[{\rm (3)}] $M$ is a Manin component and no non-Galois adjoint
rigid $a$-cover $g\colon W\to X$ induces a dominant map from a
dominant component of $\Mor(\PP^1,W)$ to $M$.
\end{enumerate}
Moreover, any cover as in {\rm (2)} to which a general member of
$M$ lifts is non-Galois. In particular, its degree is at least three.
\end{proposition}

\begin{proof}
By Lemma~\ref{eval}, (2) implies (1). Suppose that (2) holds.
Let $g\colon W\to X$ be a dominant generically finite morphism
from a smooth projective variety inducing a dominant morphism
$g_*\colon N\to M$ from a component of $\Mor(\PP^1,W)$. Take
the Stein factorization $W\to Z\xrightarrow{h}X$ of $g$. Since
$Z$ is normal and a general member of $M$ lifts to $Z$, we have
$\deg g=\deg h=1$ by (2). By Lemma~\ref{criterion}, $g$ is not
exceptional. Thus (2) implies (3).

Suppose that (2) does not hold. By Lemma~\ref{closed} there is a
finite surjective morphism $h\colon Z\to X$ of degree $>1$ with
$Z$ normal such that every $f\in M$ lifts to $Z$.

\smallskip
\noindent\textit{Step 1.}
For a general $(t,f)\in\PP^1\times M$, $d\ev_M$ is surjective by
generic smoothness. As the variation of $t$ is induced by
automorphisms of $\PP^1$, the homomorphism
$H^0(\PP^1,f^*T_X)\to T_{X,f(t)}$ is surjective. Thus $f^*T_X$
has no negative summand. Take a nonempty open subset $V\subseteq M$
consisting of free morphisms. Put
\[
  S=\PP^1\times V,\qquad e=\ev_M|_S\colon S\to X.
\]
Since $e$ is smooth and $\codim_X h(\Sing Z)\ge2$,
\[
  \dim e^{-1}(h(\Sing Z))\le\dim S-2=\dim V-1.
\]
Removing the image of $e^{-1}(h(\Sing Z))$ under the projection
$S\to V$, we may assume $e(S)\cap h(\Sing Z)=\varnothing$.
For any prime divisor $D$ on $X$ we have $D\cdot q([M])>0$.
Hence $\codim_X(X\setminus e(S))\ge2$ even after shrinking $V$.

Consider
\[
  V\times_{\Mor(\PP^1,X)}\Mor(\PP^1,Z)\longrightarrow V,
\]
where $\Mor(\PP^1,Z)\to\Mor(\PP^1,X)$ is induced by $h$.
For an ample divisor $H$ on $X$, $h^*H$ is ample and
$h^*H\cdot\widetilde f_*[\PP^1]=H\cdot q([M])$ for every lift
$\widetilde f$ of $f\in V$. Thus the fibre product is of finite
type. Take the closure $V'$ of a closed point of the generic fibre.
After shrinking $V$, the projection $\nu\colon V'\to V$ is finite
\'etale and surjective. Put $S'=\PP^1\times V'$. Evaluation of the
lifts gives a morphism $e'\colon S'\to Z$ with
\[
  h\circ e'=e\circ(1_{\PP^1}\times\nu).
\]
Since $h\circ e'$ is smooth, $dh$ is surjective at every point of
$e'(S')$. As $e'(S')\cap\Sing Z=\varnothing$ and $\dim Z=\dim X$,
$h$ is \'etale along $e'(S')$.

\smallskip
\noindent\textit{Step 2.}
Put $A=S\times_X Z$ and denote by $p\colon A\to S$ the first
projection. The morphism
\[
  S'\longrightarrow A,\qquad
  s'\longmapsto\big((1_{\PP^1}\times\nu)(s'),e'(s')\big)
\]
is finite since $S'\to S$ is finite and $p$ is separated.
It is \'etale since $S'\to S$ is \'etale and $p$ is \'etale along
the image. Thus the image is an open and closed irreducible
component $A_0$ of $A$, and $p|_{A_0}$ is \'etale.

The second projection $A\to Z$ is smooth of relative dimension
$\dim S-\dim X$. Hence $A$ is normal, every component dominates $Z$
and has dimension $\dim S$. As $p$ is finite, every component
dominates $S$.

Suppose that (1) holds. The generic fibre of $e$ is geometrically
integral. Thus
\[
  A\times_Z\Spec\C(Z)\cong
  (S\times_X\Spec\C(X))\times_{\Spec\C(X)}\Spec\C(Z)
\]
is integral, so $A=A_0$. Next suppose that $h$ is Galois with
group $G$. Then $G$ acts transitively on the field factors of
$\C(S)\otimes_{\C(X)}\C(Z)$, as the invariant ring is $\C(S)$.
Hence $A=\bigcup_{\sigma\in G}\sigma(A_0)$.

In either case $p$ is \'etale. By smooth descent $h$ is \'etale
over $e(S)$, hence everywhere by purity of the branch locus
\cite[Tag~0BMB]{Stacks}. Then $Z$ is smooth and $-K_Z\sim h^*L$
is nef and big. By Kawamata--Viehweg vanishing and Riemann--Roch,
\[
  1=\chi(Z,\cO_Z)=(\deg h)\chi(X,\cO_X)=\deg h,
\]
a contradiction. Thus (1) fails and $h$ is non-Galois.

\smallskip
\noindent\textit{Step 3.}
Take a projective resolution $r\colon W\to Z$ which is an isomorphism
over $Z\setminus\Sing Z$. Put $g=h\circ r$. By Step~1, $e'$ lifts
to a morphism $\widetilde e\colon S'\to W$ and $g$ is \'etale along
$\widetilde e(S')$. Since $g\circ\widetilde e$ is dominant and
$\dim W=\dim X$, $\widetilde e$ is dominant. For $v'\in V'$ put
$\widetilde f=\widetilde e|_{\PP^1\times\{v'\}}$ and $f=\nu(v')$.
Then
\[
  \widetilde f^*T_W\cong f^*T_X,\qquad
  \widetilde f(\PP^1)\cap\Supp R_g=\varnothing.
\]
As $V'$ is irreducible and $\widetilde f$ is free, the lifts belong
to a unique dominant component $N$ of $\Mor(\PP^1,W)$.
Since $V\subseteq g_*(N)$, $\overline{g_*(N)}=M$.

For $\widetilde\alpha=q([\widetilde f])\in\Nef_1(W)$ and $t<1$,
\[
  (K_W+t g^*L)\cdot\widetilde\alpha
  =R_g\cdot\widetilde\alpha+(t-1)L\cdot q([M])
  =(t-1)L\cdot q([M])<0.
\]
As $R_g\ge0$, $a(W,g^*L)=1$. If $\kappa(R_g)>0$, then $g$ is
exceptional. If $\kappa(R_g)=0$, then $g$ is a non-Galois adjoint
rigid $a$-cover by Step~2. Thus (3) fails.
\end{proof}

\begin{proposition}\label{attach}
Let $M_0$ be a component of $\Mor(\PP^1,X)$ satisfying {\rm (1)} and {\rm (3)}
of Theorem~\ref{main}. Let $g_i\colon\PP^1\to X$ be free morphisms
for $1\le i\le s$. Then there is a component $M$ satisfying
{\rm (1)--(3)} of Theorem~\ref{main} with
\[
 [M]=[M_0]+\sum_{i=1}^s[g_i].
\]
More precisely, one may take the component obtained by smoothing
any irreducible family of combs as in Lemma~\ref{comb} whose very
free handles are dense in $M_0$ and whose teeth are free of the
prescribed classes.
\end{proposition}

\begin{proof}
\textit{Step 1.} Let $U_0$ be the very free locus of $M_0$ and
$U_i$ the free locus of the component containing $g_i$. Choose
distinct $t_1,\ldots,t_s\in\PP^1\setminus\{0,1,\infty\}$. Put
\[
 I=\{(f,u_1,\ldots,u_s)\in U_0\times\textstyle\prod_iU_i
       \mid f(t_i)=u_i(0)\text{ for }1\le i\le s\}.
\]
The projection $\operatorname{pr}_0\colon I\to U_0$ is smooth
since $\ev_0|_{U_i}\colon U_i\to X$ is smooth for each $i\ge1$.
Moreover,
\[
  \operatorname{pr}_0(I)=\bigcap_{i=1}^s
  (\ev_{t_i}|_{U_0})^{-1}(\ev_0(U_i))
\]
is a dense open subset of $U_0$ since $\ev_{t_i}|_{U_0}$ and
$\ev_0|_{U_i}$ are smooth and dominant. Thus $I$ is nonempty
and smooth. Any irreducible component $I_0$ of $I$ is open in
$I$, hence dominates $U_0$.

\smallskip
\noindent\textit{Step 2.}
For $(f,u_1,\ldots,u_s)\in I_0$ take $s+1$ copies $D_0,\ldots,D_s$
of $\PP^1$. Identify $t_i\in D_0$ with $0\in D_i$ for $1\le i\le s$
and mark $0,1,\infty$ on $D_0$. Let $u\colon D\to X$ be given by
$u|_{D_0}=f$ and $u|_{D_i}=u_i$. By Lemma~\ref{comb} and the
irreducibility of $I_0$ there is a unique component $\overline M$
of $\overline M_{0,3}(X)$ containing the image of $I_0$.
Put $M=\overline M\cap\Mor(\PP^1,X)$. A general member of $M$
is very free and $[M]=[M_0]+\sum_i[g_i]$.

\smallskip
\noindent\textit{Step 3.}
Let $Y\to Z\xrightarrow{h}X$ be the Stein factorization of $g$
in Theorem~\ref{main}(3). Since $\deg h=\deg g>1$ and $I_0$
dominates $M_0$, we may choose $(f,u_1,\ldots,u_s)\in I_0$ such
that $f$ does not lift to $Z$. If $\widetilde u\colon D\to Z$
lifts $u$, then $h\circ\widetilde u|_{D_0}=f$, a contradiction.
By Lemma~\ref{closed} the locus of stable maps in $\overline M$
lifting to $Z$ is a proper closed subset. Hence a general member of
$M$ does not lift to $Y$. Apply Lemma~\ref{eval} to $M$.

Steps~2 and~3 apply to any irreducible family as in the last
assertion of the proposition.
\end{proof}

\begin{lemma}\label{span}
If $X$ is rationally connected, then the classes of very free
rational curves generate $B_1(X)$ as a group.
\end{lemma}

\begin{proof}
By \cite[Theorem~1.3]{TZ}, $\mathrm{CH}_1(X)$ is generated by
rational curves. Let $u\colon\PP^1\to X$ be the normalization of
a rational curve on $X$. By \cite[Proposition~2.4]{TZ} with $d=-2$,
we can attach very free teeth $v_j\colon\PP^1\to X$ to $u$ and
smooth the comb to a morphism $v\colon\PP^1\to X$ with
$H^1(\PP^1,v^*T_X(-2))=0$. Thus $v$ is very free and
\[
  [u]=[v]-\sum_j[v_j]\quad\text{in } B_1(X).
\]
See also \cite[Lemma~2.9]{Gon}.
\end{proof}

\section{Existence on a translate of the nef cone}\label{sec:cone}

\begin{lemma}\label{semigroup}
Let $q\colon B\to\Lambda$ be a surjection from a finitely generated
abelian group to a lattice with $\ker q$ finite. Assume that
$\gamma_1,\ldots,\gamma_r$ generate $B$ as a group. Put
\[
 S=\sum_i\Z_{\ge0}\gamma_i,\qquad
 C=\sum_i\R_{\ge0}q(\gamma_i)\subseteq\Lambda_{\R}.
\]
Then there exists $\delta\in S$ such that
$q(\delta)\in\Int C$ and $\delta+q^{-1}(C)\subseteq S$.
\end{lemma}

\begin{proof}
Put
\[
  P=\Bigl\{\sum_i a_iq(\gamma_i)\ \Big|\ 0\le a_i\le1\Bigr\},\qquad
  F=q^{-1}(P).
\]
As $P$ is bounded and $\ker q$ is finite, $F$ is finite. For
$b\in q^{-1}(C)$ write $q(b)=\sum_i b_iq(\gamma_i)$ with $b_i\ge0$.
Then
\[
  b-\sum_i\lfloor b_i\rfloor\gamma_i\in F,\qquad q^{-1}(C)\subseteq F+S.
\]
For each $e\in F$ write $e=x_e-y_e$ with $x_e,y_e\in S$. Put
$\delta=\sum_{e\in F}y_e+\sum_i\gamma_i$. Since the $q(\gamma_i)$
span $\Lambda_{\R}$,
\[
  q(\delta)\in\sum_iq(\gamma_i)+C\subseteq\Int C.
\]
For $e\in F$ we have
$\delta+e=x_e+\sum_{e'\ne e}y_{e'}+\sum_i\gamma_i\in S$.
Thus $\delta+q^{-1}(C)\subseteq\delta+F+S\subseteq S$.
\end{proof}

\begin{lemma}\label{cycles}
Let $X$ be a smooth weak Fano variety over $\C$. Then $B_1(X)$ is
finitely generated and $|\ker q|=|\Br(X)|$. Moreover, there are
finitely many free morphisms $f_i\colon\PP^1\to X$ such that
\[
 B_1(X)=\sum_i\Z[f_i],\qquad
 \Nef_1(X)=\sum_i\R_{\ge0}q([f_i]).
\]
\end{lemma}

\begin{proof}
\textit{Step 1.} Write $-K_X\sim_{\Q}A+E$ with $A$ ample and $E\ge0$.
Take $0<\epsilon\ll1$ rational and put $\Delta=\epsilon E$. Then
$(X,\Delta)$ is klt and
\[
 -(K_X+\Delta)\sim_{\Q}(1-\epsilon)(-K_X)+\epsilon A
\]
is ample. In particular $X$ is rationally connected by \cite{Zha}.
By \cite[Corollary~1.8]{TX} the cycle class map induces an
isomorphism
\[
  B_1(X)\xrightarrow{\ \cong\ } H_2(X,\Z).
\]
See also \cite[Theorems~1.1 and~3.2]{HW}. In particular $B_1(X)$
is finitely generated.

By Kawamata--Viehweg vanishing $H^i(X,\cO_X)=0$ for $i>0$. Hence
by the exponential sequence and comparison,
\[
  \Pic(X)\cong H^2(X,\Z),\qquad \Br(X)\cong H^3(X,\Z)_{\tors}.
\]
The universal coefficient theorem gives a surjection
\[
  \Pic(X)\cong H^2(X,\Z)\longrightarrow
  \operatorname{Hom}(H_2(X,\Z),\Z).
\]
Thus a class in $B_1(X)$ has intersection number zero with every
Cartier divisor on $X$ if and only if its image in $H_2(X,\Z)$
is torsion. Since
\[
  H^3(X,\Z)_{\tors}\cong\operatorname{Ext}^1_{\Z}(H_2(X,\Z),\Z),
\]
we have
\[
  |\ker q|=|H_2(X,\Z)_{\tors}|=|H^3(X,\Z)_{\tors}|=|\Br(X)|.
\]

\smallskip
\noindent\textit{Step 2.}
By Step~1 and Lemma~\ref{span} there are finitely many very free
morphisms whose classes generate $B_1(X)$. By
\cite[Corollary~1.3.2]{BCHM}, $X$ is a Mori dream space. Hence
$\Nef_1(X)$ is rational polyhedral. Since $-(K_X+\Delta)$ is ample,
\[
  \overline{\mathrm{NE}}_1(X)_{K_X+\Delta\ge0}=\{0\}.
\]
By \cite[Theorem~1.2]{Wu} each extremal ray of $\Nef_1(X)$ is
generated by the class of a free rational curve. For the klt case
see \cite[\S2.1]{Wu}, where \cite[Theorem~1.1]{Xu} is applied to
a general fibre of a Mori fibre space. Add one free morphism for
each extremal ray. Since a free curve deforms in a dominant family,
its numerical class is nef.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $f_i\colon\PP^1\to X$, $1\le i\le r$, as in Lemma~\ref{cycles}.
Put $\gamma_i=[f_i]$ and $S=\sum_i\Z_{\ge0}\gamma_i$.
By Lemma~\ref{semigroup} there exists $\delta\in S$ such that
\[
  q(\delta)\in\Int\Nef_1(X),\qquad
  \delta+q^{-1}(\Nef_1(X))\subseteq S.
\]
Take $M_0$ as in Lemma~\ref{handle} and put
$\eta=[M_0]$ and $\tau=q(\eta+\delta)$. Since $q(\eta)$ is nef,
$\tau\in\Int\Nef_1(X)$. Let $\beta\in B_1(X)$ with
$q(\beta)\in\tau+\Nef_1(X)$. Then
\[
  q(\beta-\eta-\delta)=q(\beta)-\tau\in\Nef_1(X),\qquad
  \beta-\eta\in\delta+q^{-1}(\Nef_1(X))\subseteq S.
\]
Write $\beta=\eta+\sum_i m_i\gamma_i$ with $m_i\in\Z_{\ge0}$.
Applying Proposition~\ref{attach} with $m_i$ copies of $f_i$ for
each $i$ gives a component $M$ of class $\beta$ satisfying (1)--(3).

By (1), $M$ is dominant. Suppose that a dominant generically finite
morphism $g\colon W\to X$ from a smooth projective variety induces
a dominant morphism $N\to M$ from a component of $\Mor(\PP^1,W)$.
Then $\deg g=1$ by (3), so $g$ is not exceptional by
Lemma~\ref{criterion}. Thus $M$ is a Manin component.
\end{proof}

\section{A family of triples of points on a plane}\label{sec:geometry}

Put $T=\PP^6$ and fix a hyperplane $H_T$ on $T$. Take homogeneous
coordinates
\[
  (z_0:\cdots:z_6:x_1:x_2:x_3:y_1:y_2:y_3)
\]
on $\PP^{12}$. Identify $\PP^{10}$ with the linear subspace of
$\PP^{12}$ defined by $\sum_i x_i=\sum_i y_i=0$. For $j=2,3$,
take general forms $A_j,B_j$ of degree $j$ in $z_0,\ldots,z_6$.
Let $V\subseteq\PP^{10}$ be defined by
\begin{equation}\label{powers}
  \sum_{i=1}^3 x_i^j=A_j(z),\qquad
  \sum_{i=1}^3 y_i^j=B_j(z),\qquad j=2,3.
\end{equation}
Put $p_i=(x_i,y_i)$, $G=\mathfrak S_3$ and $H=\langle(12)\rangle$.
The group $G$ acts on $V$ by permuting $p_1,p_2,p_3$. Put
\[
  D_{ij}=V\cap\{p_i=p_j\}\quad(1\le i<j\le3),\qquad
  D=V\cap\{p_1=p_2=p_3\}.
\]

\begin{lemma}\label{complete}
The projection $\pi\colon V\to T$ is finite and surjective.
The complete intersections $V$, $D_{ij}$ and $D$ are smooth and
irreducible of dimensions $6$, $4$ and $2$, respectively. Moreover,
\[
  -K_V\sim\pi^*H_T,\qquad \Pic(V)=\Z[\pi^*H_T].
\]
\end{lemma}

\begin{proof}
As $\sum_i x_i=\sum_i y_i=0$, \eqref{powers} gives
\[
  \prod_{i=1}^3(u-x_i)=u^3-\tfrac12 A_2(z)u-\tfrac13 A_3(z),\qquad
  \prod_{i=1}^3(u-y_i)=u^3-\tfrac12 B_2(z)u-\tfrac13 B_3(z).
\]
Thus $z=0$ implies $x_i=y_i=0$ for all $i$, a contradiction.
For $[z]\in T$, ordering the roots of each of the two cubics gives
all the points of $\pi^{-1}([z])$. Hence $\pi$ is finite and
surjective and $\cO_V(\pi^*H_T)\cong\cO_V(1)$.

Let $P$ be $\PP^{10}$, $\PP^{10}\cap\{p_i=p_j\}$ or
$\PP^{10}\cap\{p_1=p_2=p_3\}$. Put
\[
  B=\bigoplus_{j=2,3}H^0(T,\cO_T(j))^{\oplus2}.
\]
For $[z]\in T$ the evaluation map
$B\to\bigoplus_{j=2,3}\cO_T(j)|_{[z]}^{\oplus2}$ is surjective.
Thus the incidence defined by \eqref{powers} in
$(P\setminus\{z=0\})\times B$ is an affine space bundle of relative
dimension $\dim B-4$ over $P\setminus\{z=0\}$. The projection to $B$
is surjective since $\dim P\ge6$ and the four equations have no
common zero on $P\cap\{z=0\}$. By generic smoothness, $V\cap P$
is smooth of dimension $\dim P-4$. Since $V\cap P$ is a
positive-dimensional complete intersection, it is connected, hence
irreducible. By adjunction and the Lefschetz hyperplane theorem,
\[
  -K_V\sim(11-2-2-3-3)\pi^*H_T=\pi^*H_T,\qquad
  \Pic(\PP^{10})\xrightarrow{\ \cong\ }\Pic(V).
  \qedhere
\]
\end{proof}

If we replace $T$ by $\PP^n$ and $\PP^{10}$ by $\PP^{n+4}$ in
\eqref{powers}, adjunction gives $-K_V\sim(n-5)\pi^*H_T$. Thus we
take $n=6$.

Let $\cE$ be the total space of $\cO_T(1)^{\oplus2}$. Over $T$ we
have
\[
  \PP^{10}\setminus\{z=0\}\cong
  \{(p_1,p_2,p_3)\in\cE\times_T\cE\times_T\cE\mid p_1+p_2+p_3=0\},
\]
where the sum is taken in the vector space $\cE_{[z]}$. Put
$\overline X=V/G$ and $\overline Y=V/H$. Denote the quotient
morphisms by
\begin{align*}
  d_X\colon V&\longrightarrow\overline X,\quad
  (p_1,p_2,p_3)\longmapsto [p_1]+[p_2]+[p_3],\\
  d_Y\colon V&\longrightarrow\overline Y,\quad
  (p_1,p_2,p_3)\longmapsto ([p_1]+[p_2],p_3).
\end{align*}

Denote by $c_3$ and $c_2$ the morphisms
\begin{align*}
  c_3\colon&\Hilb^3(\cE/T)\longrightarrow\Sym^3_T\cE,\\
  c_2\colon&\Hilb^2(\cE/T)\times_T\cE\longrightarrow
            \Sym^2_T\cE\times_T\cE
\end{align*}
induced by the Hilbert--Chow morphisms. Take the scheme-theoretic
inverse images
\[
  X=c_3^{-1}(\overline X),\qquad Y=c_2^{-1}(\overline Y).
\]
Write $\pi_X\colon X\to\overline X$, $\pi_Y\colon Y\to\overline Y$
for the induced morphisms and $L_X,L_Y$ for the pullbacks of
$H_T$ to $X,Y$, respectively. Put
\[
  V^\circ=V\setminus\bigcup_{i<j}D_{ij},\qquad
  X^\circ=V^\circ/G\subseteq X,\qquad Y^\circ=V^\circ/H\subseteq Y.
\]

\begin{proposition}\label{res}
The varieties $X,Y$ are smooth weak Fano sixfolds with
$-K_X\sim_{\Q}L_X$ and $-K_Y\sim_{\Q}L_Y$. Each of $\pi_X,\pi_Y$
has precisely one exceptional prime divisor, denoted by $E_X,E_Y$,
respectively. Moreover,
\[
 N^1(X)_{\R}=\R[L_X]\oplus\R[E_X],\qquad
 N^1(Y)_{\R}=\R[L_Y]\oplus\R[E_Y].
\]
\end{proposition}

\begin{proof}
\textit{Step 1.}
On $\Sym^3_T\cE$ and $\Sym^2_T\cE\times_T\cE$ the quotients
$\overline X$ and $\overline Y$ are defined by $\sum_i p_i=0$ and
\eqref{powers}. Indeed, locally over $T$ the six equations are
invariant. If an invariant function is a linear combination of the
six equations, averaging the coefficients over $G$ (resp.\ $H$)
gives a linear combination with invariant coefficients.

By \cite[Theorem~2.4]{Fog} the sources of $c_3$ and $c_2$ are
smooth over $T$ of relative dimension $6$. Let $s$ denote the
vector sum on either source. Locally over $T$ the map
\[
  \xi\longmapsto\bigl(\xi-\tfrac13s(\xi),s(\xi)\bigr)
\]
identifies the source with $s^{-1}(0)\times\A^2$, where the first
entry denotes translation by $-\frac13s(\xi)$. Hence $s^{-1}(0)$
is smooth over $T$ of relative dimension $4$. As in the proof of
Lemma~\ref{complete}, the incidence defined by \eqref{powers} in
$s^{-1}(0)\times B$ is an affine space bundle over $s^{-1}(0)$.
Since $c_3$ and $c_2$ are surjective, the projection of each
incidence to $B$ is surjective. By generic smoothness $X$ and $Y$
are smooth of pure dimension $6+4-4=6$.

\smallskip
\noindent\textit{Step 2.}
Let $p\ne q$ be two points of the same fibre of $\cE\to T$ with
$2[p]+[q]\in\overline X$. Then
\[
  \pi_X^{-1}(2[p]+[q])\cong\PP^1,\qquad
  \pi_Y^{-1}((2[p],q))\cong\PP^1.
\]
In each case the fibre parametrizes the tangent directions at $p$.
The fibre of $\pi_Y$ over $([p]+[q],p)$ consists of one point.
As $D_{12}\setminus D$ is irreducible of dimension $4$, the
closures of the two families of $\PP^1$'s are prime divisors
$E_X\subseteq X$ and $E_Y\subseteq Y$.

Over $3[p]$ the fibre of $\pi_X$ has dimension $2$. Indeed, take
coordinates $u,v$ centred at $p$ on the plane. A curvilinear
subscheme of length $3$ with tangent line $v=0$ has ideal
$(v-au^2,u^3)$ for some $a\in\C$. The tangent line varies in
$\PP^1$. The only noncurvilinear subscheme has ideal $(u,v)^2$.
The fibre of $\pi_Y$ over $(2[p],p)$ is $\PP^1$. Since $\dim D=2$,
\[
  \dim\pi_X^{-1}(d_X(D))=2+2=4,\qquad
  \dim\pi_Y^{-1}(d_Y(D))=2+1=3.
\]
Thus $X^\circ$ and $Y^\circ$ are dense in $X$ and $Y$, and $E_X$
and $E_Y$ are the only exceptional prime divisors of $\pi_X$ and
$\pi_Y$, respectively. Since $X^\circ$ and $Y^\circ$ are irreducible
and $c_3,c_2$ are projective, $X,Y$ are irreducible and projective.

\smallskip
\noindent\textit{Step 3.}
Let $\overline L_X$ and $\overline L_Y$ be the pullbacks of $H_T$
to $\overline X$ and $\overline Y$. Since $\codim_V D_{ij}=2$,
$d_X$ and $d_Y$ are \'etale in codimension $1$. Both quotients
are $\Q$-factorial.
By Lemma~\ref{complete}, the ramification formula and the norm,
\[
  -K_{\overline X}\sim_{\Q}\overline L_X,\qquad
  -K_{\overline Y}\sim_{\Q}\overline L_Y,\qquad
  \rho(\overline X)=\rho(\overline Y)=1.
\]

Near a general point of $D_{12}$ write
$p_1=a+w$, $p_2=a-w$ and $p_3=-2a$. The transposition $(12)$ sends
$w$ to $-w$. As $D_{12}$ is a smooth complete intersection, the
differentials of the four equations \eqref{powers} restricted to
$w=0$ are independent. Thus we can eliminate four parameters along
$w=0$. Transversally to the image of $D_{12}$, both $\pi_X$ and
$\pi_Y$ are given by the resolution of $\A^2/\{\pm1\}$ which
records the line $\ell$ containing $w$ and $w\otimes w\in\ell^{\otimes2}$.
The resolution is the total space of $\cO_{\PP^1}(-2)$.

Let $l$ be a general fibre of $E_X\to\pi_X(E_X)$ and write
$K_X=\pi_X^*K_{\overline X}+bE_X$. Then $E_X\cdot l=-2$. As
$E_X\to\pi_X(E_X)$ is smooth along $l$, by adjunction
\[
  (K_X+E_X)|_l\sim K_{E_X}|_l\sim K_l,\qquad
  -2b=K_X\cdot l=\deg K_l-E_X\cdot l=-2+2=0.
\]
The same computation on $Y$ gives $K_Y=\pi_Y^*K_{\overline Y}$.
Hence
\[
  -K_X\sim_{\Q}\pi_X^*\overline L_X=L_X,\qquad
  -K_Y\sim_{\Q}\pi_Y^*\overline L_Y=L_Y.
\]
Since $\overline X,\overline Y$ are finite over $T$, $L_X,L_Y$
are nef and big. For a divisor $D'$ on $X$,
$D'-\pi_X^*(\pi_X)_*D'$ is supported on $E_X$. As $L_X\cdot l=0$
and $E_X\cdot l=-2$, $[L_X],[E_X]$ form a basis of $N^1(X)_{\R}$.
Similarly $[L_Y],[E_Y]$ form a basis of $N^1(Y)_{\R}$.
\end{proof}

\begin{lemma}\label{brauer}
We have $\Br(X)=0$.
\end{lemma}

\begin{proof}
By weak Lefschetz $H^2_{\et}(V,\mu_n)$ is generated by the class
of $\cO_V(1)$ for each $n>0$. Thus $\Br(V)=0$ by the Kummer
sequence. As $\codim_V(V\setminus V^\circ)=2$, by
\cite[Theorems~1.1 and~1.2]{Ces},
\[
  H^2_{\et}(V^\circ,\mathbb G_m)=\Br(V^\circ)\cong\Br(V)=0.
\]
Indeed, $H^2_{\et}(V^\circ,\mathbb G_m)$ is torsion since it injects
into $\Br(\C(V))$. Moreover
\[
  H^0(V^\circ,\cO_{V^\circ}^*)=\C^*,\qquad
  \Pic(V^\circ)\cong\Pic(V)=\Z[\pi^*H_T]
\]
with trivial $G$-action. For the finite \'etale $G$-cover
$V^\circ\to X^\circ$ we have the Hochschild--Serre spectral sequence
\[
  H^i(G,H^j_{\et}(V^\circ,\mathbb G_m))
  \ \Longrightarrow\ H^{i+j}_{\et}(X^\circ,\mathbb G_m).
\]
Clearly $H^1(G,\Z)=0$. For $p=2,3$ take a Sylow $p$-subgroup
$G_p$ of $G=\mathfrak S_3$. Since $G_p$ is cyclic,
$H^2(G_p,\C^*)\cong\C^*/(\C^*)^p=0$. Thus
\[
  [G:G_p]H^2(G,\C^*)=0\qquad(p=2,3)
\]
by restriction and corestriction. Hence $H^2(G,\C^*)=0$. It follows
that $\Br(X)\hookrightarrow\Br(X^\circ)=0$.
\end{proof}

\section{The cover of degree three}\label{sec:cubic}

Let $\varphi\colon Y\dashrightarrow X$ be the rational map induced
by the inclusion $H\subseteq G$. We have a commutative diagram
\[
  \begin{array}{ccc}
    Y &\overset{\varphi}{\dashrightarrow}& X\\
    {\scriptstyle\pi_Y}\big\downarrow &&\big\downarrow{\scriptstyle\pi_X}\\
    V/H &\longrightarrow& V/G.
  \end{array}
\]
Put
\[
  K=\C(X)=\C(V)^G,\qquad F=\C(Y)=\C(V)^H.
\]
Since $H=\langle(12)\rangle$ is not normal in $G=\mathfrak S_3$,
$F/K$ is a non-Galois extension of degree $[G:H]=3$. Denote by
$h\colon Z\to X$ the normalization of $X$ in $F$.

\begin{lemma}\label{open}
There exists an open subset $U\subseteq Y$ with
$\codim_Y(Y\setminus U)\ge2$ such that $\varphi|_U\colon U\to X$
is \'etale and
\[
  (\varphi|_U)^*L_X=L_Y|_U,\qquad (\varphi|_U)^*E_X=E_Y|_U.
\]
Moreover $\varphi|_U$ factors through an open immersion $U\hookrightarrow Z$
over $X$, and $h^{-1}(X^\circ)\cong Y^\circ$ over $X^\circ$.
\end{lemma}

\begin{proof}
A point $(\xi,p)$ of $Y$ over $z\in T$ consists of a subscheme
$\xi\subseteq\cE_z$ of length $2$ and a point $p\in\cE_z$ satisfying
the equations of $Y$. Put
\[
  U=\{(\xi,p)\in Y\mid p\notin\Supp\xi\}.
\]
Let $(\xi,p)\in Y\setminus U$. If $\xi$ is reduced, then
$\xi=\{p,q\}$ with $q\ne p$. The locus of such pairs has dimension
$4$ by Lemma~\ref{complete}, applied to $D_{13}$. If $\xi$ is
nonreduced, then $\Supp\xi=\{p\}$. Over the image of $D$ the choice
of $\xi$ is given by a tangent direction at $p$, so the locus has
dimension $2+1=3$. Thus $\codim_Y(Y\setminus U)=2$.

On $U$ we have
\[
  \varphi|_U\colon U\longrightarrow X,\qquad
  (\xi,p)\longmapsto\xi\amalg\{p\}.
\]
A deformation of $\xi\amalg\{p\}$ over a local Artinian ring
decomposes uniquely into a deformation of $\xi$ and a deformation
of $\{p\}$ since the two supports are disjoint. Thus the union
morphism from the disjoint locus in $\Hilb^2(\cE/T)\times_T\cE$
to $\Hilb^3(\cE/T)$ is \'etale. The inverse image of $X$ is $U$
by \eqref{powers} and $\sum_i p_i=0$. Hence $\varphi|_U$ is
\'etale. As $\varphi|_U$ is over $T$, $(\varphi|_U)^*L_X=L_Y|_U$.
Since $E_X$ is reduced, $(\varphi|_U)^*E_X$ is reduced. Its support
is $E_Y\cap U$ since $\xi\amalg\{p\}$ is nonreduced if and only
if $\xi$ is nonreduced.

As $U$ is normal and $\C(U)=F$, $\varphi|_U$ factors through
$h\colon Z\to X$. The induced morphism $U\to Z$ is quasi-finite
and birational, hence an open immersion by Zariski's main theorem.
Since $Y^\circ\to X^\circ$ is finite and $Y^\circ$ is normal,
$Y^\circ$ is the normalization of $X^\circ$ in $F$.
\end{proof}

In particular $E_Y\dashrightarrow E_X$ is birational. Let
$\xi\amalg\{q\}$ be a general point of $E_X$ with $\Supp\xi=\{p\}$
and $p\ne q$. The point $(\xi,q)$ belongs to $E_Y\cap U$.
In the notation of Step~3 of the proof of Proposition~\ref{res},
write the two points near $p$ as $a\pm t(1,s)$. The transverse
coordinates on $X$ are $s,t^2$. Distinguishing one of the two
points amounts to adjoining $t$ to the local ring in these
coordinates. The resulting ring is regular, hence normal. Thus
\'etale locally over a general point of $E_X$, $h$ is the disjoint
union of an isomorphism and the morphism
\[
  (s,t)\longmapsto(s,t^2)
\]
with the other coordinates fixed. In particular $h$ ramifies over
$E_X$ although $\varphi|_U$ is \'etale.

\begin{proposition}\label{nonexc}
Let $g\colon W\to X$ be a dominant generically finite morphism from
a smooth projective variety. If $\C(W)$ embeds into $F$ over $K$,
then $g$ is not exceptional in the sense of
\cite[Definition~7.4.8]{Tan26}.
\end{proposition}

\begin{proof}
Fix a $K$-embedding $\C(W)\hookrightarrow F$. Since $[F:K]=3$,
either $\C(W)=K$ or $\C(W)=F$ under this embedding. If $\C(W)=K$,
apply Lemma~\ref{criterion} to the birational morphism $g$.

Suppose that $\C(W)=F$. Take a common resolution
\[
  Y\xleftarrow{p}S\xrightarrow{r}W
\]
of the induced birational map $Y\dashrightarrow W$. Put
$b=g\circ r\colon S\to X$. Then $b=\varphi\circ p$ as rational
maps. As $b$ and $p$ induce the same morphism $S\to T$,
\[
  b^*L_X=p^*L_Y,\qquad b^*K_X\sim_{\Q}p^*K_Y
\]
by Proposition~\ref{res}. Let $A_i$ be the $p$-exceptional prime
divisors. By Lemma~\ref{open},
\[
  (b^*E_X)|_{p^{-1}(U)}=(p^*E_Y)|_{p^{-1}(U)}.
\]
Since $\codim_Y(Y\setminus U)\ge2$, every prime divisor contained
in $S\setminus p^{-1}(U)$ is $p$-exceptional. Hence
\[
  N^1(S)_{\R}=\R[p^*L_Y]+\R[p^*E_Y]+\sum_i\R[A_i]
             =b^*N^1(X)_{\R}+\sum_i\R[A_i].
\]
Apply Lemma~\ref{criterion} with $P=Y$.
\end{proof}

\section{Two components of the same class}\label{sec:two}

\begin{lemma}\label{good}
There is an irreducible family $N$ of very free morphisms
$u\colon\PP^1\to U\subseteq Y$, open in a component of
$\Mor(\PP^1,Y)$, satisfying the following.
\begin{enumerate}
\item[{\rm (1)}] For every finite dominant morphism $P\to Y$ of
degree $>1$ from a normal variety, a general $u\in N$ does not
lift to $P$.
\item[{\rm (2)}] Put $\beta=[\varphi\circ u]$ in $B_1(X)$.
Then $q(\beta)\in\Int\Nef_1(X)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Proposition~\ref{res}, $-K_Y$ is nef and big. Write
$-K_Y\sim_{\Q}A+E$ with $A$ ample and $E\ge0$. For $0<\epsilon\ll1$,
$(Y,\epsilon E)$ is klt and $-(K_Y+\epsilon E)$ is ample. Hence
$Y$ is rationally connected by \cite{Zha}.
Take a component $N_0$ of $\Mor(\PP^1,Y)$ as in Lemma~\ref{handle}.
Since $\rho(Y)=2$, by Lemma~\ref{span} there exists a very free
morphism $v\colon\PP^1\to Y$ with
\[
  q([v])\notin\R q([N_0]).
\]
Denote by $N_1$ the component containing $v$. By
Proposition~\ref{attach} there is a component of class $[N_0]+[N_1]$
satisfying (1)--(3) of Theorem~\ref{main} on $Y$. Let $N$ be the
open subset of this component consisting of very free morphisms
with image in $U$. Since evaluation is smooth on the free locus
and $\codim_Y(Y\setminus U)\ge2$, a general free curve avoids
$Y\setminus U$. Thus $N\ne\varnothing$ and (1) holds.

Take general $u\in N$, $u_0\in N_0$ and $u_1\in N_1$. We may
assume $u_i(\PP^1)\subseteq U$ for $i=0,1$. By
Lemma~\ref{open}, $\varphi\circ u_i$ is very free and, for
$w=u,u_0,u_1$,
\[
  \begin{pmatrix} L_X\cdot q([\varphi\circ w])\\ E_X\cdot q([\varphi\circ w])\end{pmatrix}
  =
  \begin{pmatrix} L_Y\cdot q([w])\\ E_Y\cdot q([w])\end{pmatrix}.
\]
By Proposition~\ref{res} these are coordinates with respect to
the dual bases of $N_1(X)_{\R}$ and $N_1(Y)_{\R}$. Hence
\[
  q(\beta)=q([\varphi\circ u_0])+q([\varphi\circ u_1])
\]
is the sum of two linearly independent nef classes. Since
$\rho(X)=2$, $q(\beta)\in\Int\Nef_1(X)$.
\end{proof}

\begin{lemma}\label{fields}
Let $N$ be a nonempty open subset of a component of $\Mor(\PP^1,Y)$
consisting of very free maps into $U$ and satisfying {\rm (1)} of
Lemma~\ref{good}. Let $h'\colon Z'\to X$ be a
finite dominant morphism from a normal variety. If $\varphi\circ u$ lifts
to $Z'$ for general $u\in N$, then $\C(Z')$ embeds into $F$ over $K$.
Moreover, for general $u\in N$ the morphism $\varphi\circ u$ has exactly
one lift to $Z$.
\end{lemma}

\begin{proof}
Write
\[
  F\otimes_K\C(Z')\cong\prod_{i=1}^r F_i
\]
as a product of finite field extensions of $F$. Let $p_i\colon P_i\to Y$
be the normalization of $Y$ in $F_i$. Take a nonempty open subset
$U'\subseteq U$ over which the base change of $h'$ is finite
\'etale. By normality,
\[
  U'\times_X Z'\cong\coprod_{i=1}^r p_i^{-1}(U')\quad\text{over }U'.
\]
For general $u\in N$, $u^{-1}(U')$ is nonempty. If
$\widetilde u\colon\PP^1\to Z'$ lifts $\varphi\circ u$, the morphism
\[
  (u,\widetilde u)|_{u^{-1}(U')}\colon u^{-1}(U')\longrightarrow U'\times_X Z'
\]
has image in $p_i^{-1}(U')$ for some $i$. By properness of $p_i$
we obtain a lift $\PP^1\to P_i$ of $u$. By Lemma~\ref{good}(1) we
may choose $u$ outside the finitely many proper closed loci of
lifts to $P_j$ with $[F_j:F]>1$. Thus $[F_i:F]=1$ and
$\C(Z')\to F_i\cong F$ is a $K$-embedding.

For $Z'=Z$ we have
\[
  F\otimes_K F\cong F\times F',\qquad [F':F]=2.
\]
Indeed, the minimal polynomial over $K$ of a primitive element of
$F$ has exactly one root in $F$, since $F/K$ is cubic and
non-Galois. A general $u\in N$ does not lift to the normalization
of $Y$ in $F'$. The factor $F$ gives the lift
$\PP^1\xrightarrow{u}U\hookrightarrow Z$. Two lifts agreeing on
$u^{-1}(U')$ agree on $\PP^1$ since $h$ is separated.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{six}]
By Proposition~\ref{res} and Lemma~\ref{brauer},
$\rho(X)=2$ and $\Br(X)=0$. Take $N$ and $\beta$ as in
Lemma~\ref{good}. By Lemma~\ref{fields}, after shrinking $N$,
for every $u\in N$ the unique lift of $\varphi\circ u$ to $Z$ is
$\PP^1\xrightarrow{u}U\hookrightarrow Z$.

\smallskip
\noindent\textit{Step 1.}
Fix an integer $m\ge2$. Take distinct points
$t_1,\ldots,t_{m-1}\in\PP^1\setminus\{0,1,\infty\}$. Let
$J\subseteq N^m$ be the locus of $(u_0,\ldots,u_{m-1})$ such that
\[
  x_i=\varphi(u_0(t_i))=\varphi(u_i(0))\in X^\circ
  \qquad(1\le i<m).
\]
The first projection $J\to N$ is smooth since
$\varphi\circ\ev_0\colon N\to X$ is smooth. In $J$ put
\begin{align*}
  I&=\{(u_0,\ldots,u_{m-1})\in J\mid
             u_i(0)=u_0(t_i)\text{ for }1\le i<m\},\\
  I'&=\{(u_0,\ldots,u_{m-1})\in J\mid
             u_1(0)\ne u_0(t_1),\ u_i(0)=u_0(t_i)\text{ for }2\le i<m\}.
\end{align*}
Since $Y^\circ\to X^\circ$ is finite \'etale, its diagonal is open
and closed in $Y^\circ\times_{X^\circ}Y^\circ$. Thus $I$ and $I'$
are open and closed in $J$.

As $\ev_0(N)$ is dense and open in $Y$,
\[
  X^\circ\setminus h(Y^\circ\setminus\ev_0(N))
\]
is a nonempty open subset of $X^\circ$. For general $u_0\in N$,
$\varphi(u_0(t_i))$ belongs to this open subset for every $i$.
Thus all three points of $h^{-1}(x_i)$ belong to $\ev_0(N)$.
Choosing $u_i(0)$ independently for $1\le i<m$ gives
$I\ne\varnothing$ and $I'\ne\varnothing$. Take irreducible
components $I_0$ of $I$ and $I'_0$ of $I'$. Since $J$ is smooth,
$I_0$ and $I'_0$ are open in $J$, hence dominate $N$.

\smallskip
\noindent\textit{Step 2.}
For $(u_0,\ldots,u_{m-1})\in I_0\cup I'_0$, take $m$ copies
$D_0,\ldots,D_{m-1}$ of $\PP^1$. Mark $0,1,\infty$ on $D_0$
and identify $t_i\in D_0$ with $0\in D_i$ for $1\le i<m$.
On the resulting curve $D$ take the morphism $f\colon D\to X$
defined by $f|_{D_i}=\varphi\circ u_i$ for $0\le i<m$.
By Lemma~\ref{comb} the combs parametrized by $I_0$ (resp.\ $I'_0$)
smooth in a unique component $M_m$ (resp.\ $M'_m$) of
$\Mor(\PP^1,X)$. A general member of each component is very free and
\[
  [M_m]=[M'_m]=\sum_{i=0}^{m-1}[\varphi\circ u_i]=m\beta.
\]

For $(u_0,\ldots,u_{m-1})\in I_0$ the $u_i$ give a morphism
$D\to U\subseteq Y$. Denote by $P_m$ the component of
$\Mor(\PP^1,Y)$ obtained by smoothing the combs on $Y$ parametrized
by $I_0$. Since $I_0$ dominates $N$, by Proposition~\ref{attach}
$P_m$ satisfies Theorem~\ref{main}(1)--(3) on $Y$. The locus of
maps with image in $U$ is open by properness of the universal
curve. Thus we may smooth $D\to Y$ in $U$. Composing the smoothing
with $\varphi|_U$ gives a smoothing of $f$, hence a member of $M_m$.

At a general $u\in P_m$ the differential of composition with
$\varphi|_U$ is the isomorphism
\[
  H^0(\PP^1,u^*T_Y)\xrightarrow{\ \cong\ }
  H^0(\PP^1,(\varphi\circ u)^*T_X)
\]
induced by $d(\varphi|_U)$. Since $u$ and $\varphi\circ u$ are
very free, $P_m$ and $M_m$ are smooth at $u$ and $\varphi\circ u$,
respectively. Thus the rational map
\[
  P_m\dashrightarrow M_m,\qquad u\longmapsto\varphi\circ u
\]
is dominant and generically finite. Apply Lemma~\ref{fields} to
the open subset of $P_m$ parametrizing very free morphisms into
$U$. A general member of $M_m$ has a unique lift to $Z$. Since
$U\hookrightarrow Z$ is an open immersion, $P_m\dashrightarrow M_m$
is birational.

Let $(u_0,\ldots,u_{m-1})\in I'_0$. Suppose that
$\widetilde f\colon D\to Z$ lifts $f$. By the choice of $N$,
$\widetilde f|_{D_i}=u_i$ under $U\subseteq Z$. At the node
$D_0\cap D_1$ this gives $u_0(t_1)=u_1(0)$, a contradiction.
By Lemma~\ref{closed} a general member of $M'_m$ does not lift to
$Z$. Thus $M_m\ne M'_m$.

\smallskip
\noindent\textit{Step 3.}
Let $h'\colon Z'\to X$ be a finite surjective morphism with $Z'$
normal. Suppose that a general member of $M_m$ (resp.\ $M'_m$)
lifts to $Z'$. By Lemma~\ref{closed} every comb parametrized by
$I_0$ (resp.\ $I'_0$) lifts to $Z'$. Restricting a lift to $D_0$
gives a lift of $\varphi\circ u_0$. Since $I_0$ and $I'_0$ dominate
$N$, Lemma~\ref{fields} gives a $K$-embedding
\[
  K\subseteq\C(Z')\hookrightarrow F,\qquad [F:K]=3.
\]
In particular, if $\deg h'>1$, then $\C(Z')\cong F$ over $K$.
By normality $Z'\cong Z$ over $X$.

Let $g\colon W\to X$ be a dominant generically finite morphism from
a smooth projective variety. Suppose that $g$ induces a dominant
morphism from a component of $\Mor(\PP^1,W)$ to $M_m$ or $M'_m$.
Take the Stein factorization $W\to Z'\xrightarrow{h'}X$ of $g$.
Then $\C(W)=\C(Z')$ embeds into $F$ over $K$. By
Proposition~\ref{nonexc}, $g$ is not exceptional. Thus $M_m$
and $M'_m$ are Manin components.

\smallskip
\noindent\textit{Step 4.}
By Steps~2 and~3, for any normal finite cover of $X$ of degree $>1$
a general member of $M'_m$ does not lift to the cover. Thus the
geometric generic fibre of $\ev_{M'_m}$ is integral by
Lemma~\ref{eval}.

Put $E=\C(\PP^1\times P_m)$. The birational map in Step~2 gives
a $K$-isomorphism $\C(\PP^1\times M_m)\cong E$ since
\[
  \ev_{M_m}(t,\varphi\circ u)=\varphi(\ev_{P_m}(t,u))
\]
for general $u\in P_m$. By Proposition~\ref{attach} and
Lemma~\ref{eval}, $F=\C(Y)$ is algebraically closed in $E$.
Let $\overline K$ be an algebraic closure of $K$. Then
\begin{align*}
  \C(\PP^1\times M_m)\otimes_K\overline K
  &\cong E\otimes_F(F\otimes_K\overline K)\\
  &\cong\prod_{\sigma\in\operatorname{Hom}_K(F,\overline K)}
       E\otimes_{F,\sigma}\overline K.
\end{align*}
Fix a $K$-embedding $\sigma\colon F\hookrightarrow\overline K$.
For any finite extension $F_1/F$ in $\overline K$ write
$F_1\cong F[t]/(P)$ with $P$ monic and irreducible. The coefficients
of any monic factor of $P$ in $E[t]$ are algebraic over $F$, hence
belong to $F$. Thus $E\otimes_F F_1\cong E[t]/(P)$ is a field.
Taking the union over $F_1$ shows that $E\otimes_{F,\sigma}\overline K$
is a field. Since every component of the geometric generic fibre
dominates the generic fibre by flatness, the number of irreducible
components is
\[
  \#\operatorname{Hom}_K(F,\overline K)=[F:K]=3.
\]

\smallskip
\noindent\textit{Step 5.}
Let $f$ be a very free member of $M_m$ or $M'_m$ and let
$B\subseteq\PP^1$ be a subscheme of length $2$. Since
$H^1(\PP^1,f^*T_X(-B))=0$, the restriction morphism
\[
  \Mor(\PP^1,X)\longrightarrow\Mor(B,X),\qquad f\longmapsto f|_B
\]
is smooth at $f$. If $B$ is reduced, the constant maps form the
diagonal in $X\times X$. If $B$ is nonreduced, choosing a local
parameter identifies $\Mor(B,X)$ with $T_X$ and the constant maps
with the zero section. In either case the codimension is $6$.
As $\dim\Hilb^2(\PP^1)=2<6$, a general member of $M_m$ or $M'_m$
separates points and tangent vectors, hence is a closed immersion.
\end{proof}

\begin{remark}\label{cubicremark}
Take a resolution $W$ of the graph of $\varphi$ which is an
isomorphism over $U$. Denote by $g\colon W\to X$ the induced
morphism. Since $\C(W)=F$, by the proof of
Proposition~\ref{nonexc}, $g$ is a non-Galois $a$-cover of degree
$3$, $\kappa(R_g)=0$ and $g_*$ is injective on $F(W,g^*L_X)$.
The open subset of $P_m$ parametrizing very free curves in $U$ is
also open in a dominant component of $\Mor(\PP^1,W)$. By Step~2
of the proof of Theorem~\ref{six} this component dominates $M_m$.
By Steps~2 and~3 no dominant component on a cover of degree $>1$
dominates $M'_m$.
\end{remark}

\begin{remark}\label{versions}
In \cite[Definition~2.9]{Oka} the component $N$ of $\Mor(\PP^1,W)$
inducing a dominant morphism to $M$ need not be dominant. Since
$\ev_M$ is dominant, $g\colon W\to X$ is dominant. Since $g^*L$ is
big by the hypothesis in \cite[Definition~2.4]{Oka}, $\dim W=\dim X$.
For $W$ singular take a resolution $r\colon W'\to W$ and a dense
open subset $W^0\subseteq W$ over which $r$ is an isomorphism.
Since $\dim g(W\setminus W^0)<\dim X$, a lift to $W$ of a general
$f\in M$ meets $W^0$. The induced rational map $\PP^1\dashrightarrow W'$
extends to a morphism by properness. The proof of Theorem~\ref{main}
and Step~3 of the proof of Theorem~\ref{six} only use the existence
of a lift of a general member. Thus Corollary~\ref{count} and
Theorem~\ref{six} hold with \cite[Definition~2.9]{Oka} as well.

For $M=M_m$ or $M'_m$, suppose that $\ev_M$ factors rationally
through $g\colon W\to X$ as in \cite[Definition~6.2]{LT}.
Replacing $W$ by a resolution and $g$ by the composite, we may
assume that $W$ is smooth. Restricting $\PP^1\times M\dashrightarrow W$ to
$\PP^1\times\{f\}$ for general $f\in M$ gives a rational lift of
$f$ which extends by properness. By Step~3 of the proof of
Theorem~\ref{six} and Proposition~\ref{nonexc}, we have
\[
  a(W,g^*L_X)=1,\qquad \kappa(R_g)=0,\qquad
  g_*|_{F(W,g^*L_X)}\ \text{is injective}.
\]
Thus $M_m$ and $M'_m$ satisfy \cite[Definition~6.2]{LT} and
$[M_m]=[M'_m]$ even modulo algebraic equivalence.
\end{remark}

\end{document}